\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=16.3cm,textheight=23.4cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,needspace}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi
\allowdisplaybreaks[1]
\AtBeginDocument{\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 2pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 1pt}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}

\newcommand{\ind}{\mathbf 1}

\usepackage{esint,bm,mathrsfs}
\DeclareMathOperator{\supp}{supp}

\title[Capacity in Drury--Arveson Space]{Capacity in Drury--Arveson Space}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\makeatother
\date{}
\hypersetup{pdftitle={Capacity in Drury–Arveson Space},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng}}

\begin{document}
\begin{abstract}
We answer Arcozzi's Carleson-measure question for the Drury--Arveson space on the unit ball of a separable complex Hilbert space: a positive measure is Carleson if and only if its mass on every compact set is bounded by a constant times the capacity for the real part of the reproducing kernel. The comparison between the squared embedding norm and the capacity-testing constant holds with dimension-independent factors \(1\) and \(17286\); the multiplier characterization is not addressed.
\end{abstract}
\maketitle

\section{Introduction}
Let $B$ be the open unit ball of a separable complex Hilbert space $H$.
Write $\mathcal D$ for the reproducing kernel Hilbert space with kernel
$K(x,z)=(1-\langle x,z\rangle)^{-1}$, with the inner product linear in its first entry.
Arcozzi \cite{A} asks for a geometric description of Carleson measures in infinite dimension. The bilinear test recalled there involves arbitrary nonnegative functions. We give a compact-set test. For finite-dimensional background see \cite{ARS}.

For $x,z\in B$ put
\[
 D(x,z)=1-\Re\langle x,z\rangle,\quad
 \Delta(x,z)=|1-\langle x,z\rangle|,\quad R(x,z)=\frac{D(x,z)}{\Delta(x,z)^2}.
\]
For a nonempty compact $E\subset B$ let $\mathcal P(E)$ denote the Borel probabilities on $E$. Define
\[
 I(\sigma)=\iint R(x,z)\,d\sigma(x)d\sigma(z),\qquad
 C(E)=\left(\min_{\sigma\in\mathcal P(E)}I(\sigma)\right)^{-1},
 \quad C(\varnothing)=0.
\]
The minimum and its positivity are justified below.

\begin{theorem}\label{thm-main}
For any finite positive Borel measure $\mu$ on $B$, let $B_\mu=\sup_E\mu(E)/C(E)$ over nonempty compact sets. Then
\[
 B_\mu\le \|\mathcal D\hookrightarrow L^2(\mu)\|^2\le17286 B_\mu.
\]
An unbounded embedding is interpreted as having infinite norm.
\end{theorem}

\section{Real-part kernel and compact energies}
\begin{lemma}\label{lem-real}
The kernel $R$ is positive definite, $R\ge1/2$, and, if $C_R$ denotes the squared embedding norm of its complex reproducing kernel space $\mathcal H_R$, then
\[
 C_R\le\|\mathcal D\hookrightarrow L^2(\mu)\|^2\le2C_R.
\]
\end{lemma}
\begin{proof}
The series $K(x,z)=\sum_{m\ge0}\langle x,z\rangle^m$ is absolutely convergent on $B\times B$. Its finite quadratic forms are nonnegative since the $m$th form equals the squared norm of a linear combination of tensor powers of the points. Thus $K$ is positive definite. For real $a_j$, symmetry of the real part and antisymmetry of the imaginary part give
\[
 \sum_{j,k} a_ja_k R(x_j,x_k)=\sum_{j,k} a_ja_k K(x_j,x_k)\ge0.
\]
For complex $c_j=a_j+ib_j$, the mixed terms in the real symmetric kernel sum cancel:
\[
 \sum_{j,k}c_j\overline{c_k}R(x_j,x_k)
  =\sum_{j,k}a_ja_kR(x_j,x_k)+\sum_{j,k}b_jb_kR(x_j,x_k)\ge0.
\]
Writing $v=\langle x,z\rangle$, we have $2D-\Delta^2=2-2\Re v-(1-2\Re v+|v|^2)=1-|v|^2>0$, so $R>1/2$.

For $0<r<1$ set $d\mu_r=\ind_{\{\|x\|\le r\}}d\mu$. Let $J_K$ and $J_R$ be evaluation from the two kernel spaces into $L^2(\mu_r)$. Both diagonal kernels equal $(1-\|x\|^2)^{-1}$; for either evaluation map,
\[
 \|Jf\|_2^2\le\|f\|^2\int (1-\|x\|^2)^{-1}d\mu_r(x)
 \le\frac{\mu(B)}{1-r^2}\|f\|^2 .
\]
For $g\in L^2(\mu_r)$, the adjoint is the kernel integral
$J_K^*g=\int g(z)K(\cdot,z)d\mu_r(z)$, checked against each $f$ by the reproducing identity; the analogous statement holds for $R$. These integrals exist since the section norms are uniformly bounded on the support of $\mu_r$ and $L^2(\mu_r)\subset L^1(\mu_r)$. Fubini gives
\[
 \|J_K^*g\|^2=\iint g(z)\overline{g(x)}K(x,z)d\mu_r(z)d\mu_r(x).
\]
When $g$ is real, the imaginary part integrates to zero, so $\|J_K^*g\|^2=\|J_R^*g\|^2$. For $g=a+ib$, with $a,b$ real, symmetry gives the exact decomposition
\[
 \|J_R^*g\|^2=\|J_R^*a\|^2+\|J_R^*b\|^2,
 \qquad\|g\|_2^2=\|a\|_2^2+\|b\|_2^2 .
\]
Consequently the norm squared of $J_R^*$ equals the supremum of its quadratic form over unit real inputs. This is at most $\|J_K^*\|^2$. Conversely,
\[
 \|J_K^*g\|^2\le2\bigl(\|J_K^*a\|^2+\|J_K^*b\|^2\bigr)
 =2\bigl(\|J_R^*a\|^2+\|J_R^*b\|^2\bigr)
 \le2\|J_R^*\|^2\|g\|_2^2.
\]
The operator and adjoint have equal norms. Taking the supremum over $r\uparrow1$ gives the full embedding norms by monotone convergence, including infinite values.
\end{proof}

\begin{lemma}\label{lem-energy}
On each nonempty compact $E\subset B$, the minimum defining $C(E)$ exists, and $0<C(E)\le2$. Finite-support probabilities approximate its energy. For a finite complex measure $\nu$ supported on $E$,
\[
 \left\|\int R(\cdot,z)d\nu(z)\right\|_{\mathcal H_R}^2
 =\iint R(x,z)d\nu(z)d\overline\nu(x).
\]
The corresponding formula also holds for $K$ in $\mathcal D$.
\end{lemma}
\begin{proof}
Compactness gives $\max_E\|z\|<1$, so both kernels are bounded and continuous on $E^2$. The set $\mathcal P(E)$ is weakly compact. The energy is continuous for weak convergence: a continuous function on $E^2$ is uniformly approximable by finite linear combinations of $a(x)b(z)$ by Stone--Weierstrass, and integrals of these products converge by weak convergence in each factor. The energy is bounded below by $1/2$ and finite. To approximate any probability, partition $E$ into finitely many Borel pieces of diameter at most $\eta$, choose one point in each nonempty piece and assign it the probability of the piece. The discrepancy in each kernel integral is bounded by the modulus of uniform continuity at $2\eta$ and hence tends to zero. Finally, the kernel section map is norm-continuous because its squared distance is the sum of two diagonal entries minus twice the real part of the off-diagonal entry. Its Bochner integral exists against a finite complex measure on $E$. Expanding the inner product of two such integrals yields the claimed energy identity by Fubini.
\end{proof}

\section{Denominator comparisons and the maximum principle}
\begin{lemma}\label{lem-geom}
For $a,b,c\in B$,
\[
 D(a,c)\le2(D(a,b)+D(b,c)),\qquad
 \Delta(a,c)\le3(\Delta(a,b)+\Delta(b,c)).
\]
\end{lemma}
\begin{proof}
Put $h(a)=1-\|a\|^2$. Then
$2D(a,c)=\|a-c\|^2+h(a)+h(c)$.
By the norm triangle inequality followed by $(u+v)^2\le2u^2+2v^2$,
\[
\begin{aligned}
2D(a,c)&\le2\|a-b\|^2+2\|b-c\|^2+h(a)+h(c)\\
&\le2\bigl(\|a-b\|^2+h(a)+h(b)\bigr)
 +2\bigl(\|b-c\|^2+h(b)+h(c)\bigr).
\end{aligned}
\]
For the second estimate use
\[
 1-\langle a,c\rangle=(1-\langle a,b\rangle)+(1-\langle b,c\rangle)
 -h(b)-\langle a-b,c-b\rangle .
\]
Here $h(b)\le D(a,b)+D(b,c)$ and by Cauchy--Schwarz,
\[
 |\langle a-b,c-b\rangle|\le2\sqrt{D(a,b)D(b,c)}
 \le D(a,b)+D(b,c).
\]
Since $D\le\Delta$, the ordinary complex triangle inequality proves the assertion.
\end{proof}

\begin{lemma}\label{lem-box}
Suppose a finite positive measure $\lambda$ is supported on a compact $F\subset B$ and $U(x)=\int R(x,z)d\lambda(z)\le1$ on $F$. Then for every $x\in B$ and $s>0$,
\[
 \lambda\{z:\Delta(x,z)<s\}\le81s.
\]
\end{lemma}
\begin{proof}
For $s\ge1/2$ put $L=\lambda(F)$. By Lemma \ref{lem-real},
\[
 L^2/2\le I(\lambda)=\int_F U\,d\lambda\le L.
\]
Thus $L=0$ or $L\le2$, and $L\le81s$. For $0<s<1/2$, an empty box makes the inequality immediate. Otherwise $r=\|x\|>1-s$, since $\Delta(x,z)\ge1-\|x\|\|z\|\ge1-r$. Set $e=x/r$ and $w=(1-s)e$. Write $q=1-\langle e,z\rangle$; then $\Re q\ge0$, and
\[
 \Delta(x,z)^2=(1-r)^2+2r(1-r)\Re q+r^2|q|^2\ge r^2|q|^2.
\]
Therefore on the box
\[
 \Delta(w,z)=|s+(1-s)q|\le s+\tfrac{1-s}{r}\Delta(x,z)<2s<3s,
 \quad D(w,z)=s+(1-s)\Re q\ge s.
\]
In particular $R(w,z)>1/(9s)$, while
$K(w,w)=(2s-s^2)^{-1}\le1/s$.
Let $\tau$ be the restricted measure and $m=\tau(F)$. By positivity,
\[
 I(\tau)\le\int U\,d\tau\le m.
\]
On the other hand, by the kernel-integral identity of Lemma \ref{lem-energy} and the reproducing inequality in $\mathcal D$,
\[
\begin{aligned}
 I(\tau)&=\left\|\int K(\cdot,z)d\tau(z)\right\|_{\mathcal D}^2\\
 &\ge K(w,w)^{-1}\left|\int K(w,z)d\tau(z)\right|^2\\
 &\ge s\left(\int R(w,z)d\tau(z)\right)^2
 \ge m^2/(81s).
\end{aligned}
\]
The equality uses cancellation of the imaginary part in the double integral against the real measure $\tau$. If $m>0$, division by $m$ gives the desired bound; the case $m=0$ also satisfies it.
\end{proof}

\begin{proposition}\label{prop-max}
Under the hypotheses of Lemma \ref{lem-box}, $U(x)\le1440$ on all of $B$.
\end{proposition}
\begin{proof}
For nonempty $F$, choose $y\in F$ minimizing $\delta=\Delta(x,y)>0$. Set $d=D(x,y)\le\delta$. For $z\in F$ the minimum property and Lemma \ref{lem-geom} yield
$\Delta(y,z)\le3(\delta+\Delta(x,z))\le6\Delta(x,z)$.
On the region $D(x,z)\ge4d$ the same lemma gives
\[
 D(y,z)\ge D(x,z)/2-d\ge D(x,z)/4.
\]
It follows that
\[
 R(x,z)=\frac{D(x,z)}{\Delta(x,z)^2}
 \le\frac{4D(y,z)}{(\Delta(y,z)/6)^2}=144R(y,z).
\]
Its potential contribution is at most $144U(y)\le144$.
On the complement partition the points into
$A_j=\{z\in F:D(x,z)<4d,\ 2^j\delta\le\Delta(x,z)<2^{j+1}\delta\}$,
$j\ge0$. Here $R(x,z)\le4d/(2^{2j}\delta^2)$, and Lemma \ref{lem-box} gives
$\lambda(A_j)\le81\,2^{j+1}\delta$. Summing the nonnegative integrals,
\[
 \sum_{j\ge0}\int_{A_j}R(x,z)d\lambda(z)
 \le\frac{648d}{\delta}\sum_{j\ge0}2^{-j}
 =1296d/\delta\le1296 .
\]
The sum of the two bounds is $1440$. If $F=\varnothing$, $\lambda=0$.
\end{proof}

\section{Equilibrium measures}
\begin{lemma}\label{lem-eq}
For a nonempty compact $E$ let $\sigma_E$ minimize the energy and set
$\lambda_E=C(E)\sigma_E$, $U_E=\int R(\cdot,z)d\lambda_E(z)$. Then
\[
 \lambda_E(E)=C(E),\quad \|U_E\|_{\mathcal H_R}^2=C(E),\quad
 1\le U_E\text{ on }E,\quad U_E=1\text{ on }\supp\lambda_E,\quad U_E\le1440\text{ on }B.
\]
\end{lemma}
\begin{proof}
The energy identity gives
$\|U_E\|^2=C(E)^2 I(\sigma_E)=C(E)$.
For $x\in E$ the probability $(1-t)\sigma_E+t\delta_x$ is admissible for $0\le t\le1$. Expand its energy:
\[
\begin{aligned}
 I((1-t)\sigma_E+t\delta_x)-I(\sigma_E)
 &=2t\left(\int R(x,z)d\sigma_E(z)-I(\sigma_E)\right)\\
 &\qquad+t^2 I(\delta_x-\sigma_E)\\
 &=2tC(E)^{-1}(U_E(x)-1)+t^2 I(\delta_x-\sigma_E)\ge0.
\end{aligned}
\]
The last energy is finite by compactness. Divide by $t>0$ and let $t\downarrow0$ to obtain $U_E(x)\ge1$. Also
$\int U_Ed\sigma_E=C(E)I(\sigma_E)=1$.
A point in $\supp\sigma_E$ where $U_E>1$ would, by continuity, have a neighborhood of positive $\sigma_E$-mass on which $U_E\ge1+\eta$ for some $\eta>0$, contradicting this equality. Thus $U_E=1$ on the support. Proposition \ref{prop-max} applies to $\lambda_E$ and gives the global bound.
\end{proof}

\section{Dyadic energy and the strong capacity estimate}
\begin{proposition}\label{prop-strong}
For $f\in\mathcal H_R$ and any finite family of compact sets $F_j\subset\{|f|\ge2^j\}$ indexed by integers,
\[
 \sum_j4^j C(F_j)\le2881\|f\|_{\mathcal H_R}^2.
\]
\end{proposition}
\begin{proof}
Remove empty sets and put $c_j=C(F_j)$, $\lambda_j=\lambda_{F_j}$ and $M=1440$. The continuous unimodular phase $\phi_j(z)=f(z)/|f(z)|$ is defined on $F_j$ since $|f(z)|\ge2^j>0$. Set
\[
 g_j=\int_{F_j}\phi_j(z)R(\cdot,z)d\lambda_j(z),\qquad
 G=\sum_j2^jg_j,\qquad S=\sum_j4^jc_j.
\]
By the reproducing identity and the mass formula,
\[
 \langle f,g_j\rangle=\int_{F_j}\overline{\phi_j(z)}f(z)d\lambda_j(z)
 =\int_{F_j}|f(z)|d\lambda_j(z)\ge2^jc_j .
\]
For each pair, positivity of $R$ gives
\[
\begin{aligned}
 |\langle g_i,g_j\rangle|
 &\le\iint_{F_i\times F_j}R(z,x)d\lambda_i(x)d\lambda_j(z)\\
 &=\int U_{F_i}(z)d\lambda_j(z).
\end{aligned}
\]
For $i=j$ the right side is $c_j$, since $U_{F_j}=1$ on the support. For $i<j$ it is at most $Mc_j$. Consequently
\[
\begin{aligned}
 \|G\|^2
 &=\sum_j4^j\|g_j\|^2+2\Re\sum_{i<j}2^{i+j}\langle g_i,g_j\rangle\\
 &\le S+2M\sum_j2^jc_j\sum_{i<j}2^i
 \le S+2M\sum_j4^jc_j=(1+2M)S .
\end{aligned}
\]
The last inequality uses $\sum_{i<j}2^i\le\sum_{i=-\infty}^{j-1}2^i=2^j$. Since $S\le\Re\langle f,G\rangle\le\|f\|\sqrt{(1+2M)S}$, either $S=0$ or division by $\sqrt S$ and squaring gives $S\le2881\|f\|^2$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm-main}]
The lower bound follows by testing the real-kernel embedding on $U_E$:
\[
 \mu(E)\le\int_E|U_E|^2d\mu\le C_R\|U_E\|^2=C_R C(E).
\]
Take the supremum over compact $E$ and use Lemma \ref{lem-real}.

For the converse assume $B_\mu<\infty$. For each finite set of integers choose compacts $F_j\subset\{|f|\ge2^j\}$. Proposition \ref{prop-strong} yields
\[
 \sum_j4^j\mu(F_j)\le B_\mu\sum_j4^jC(F_j)\le2881B_\mu\|f\|^2.
\]
The functions in $\mathcal H_R$ are continuous by continuity of the kernel section map. The level sets are Borel, and $B$ is Polish, so finite Borel $\mu$ is inner regular. For a fixed finite index set choose $F_j$ with $\mu(F_j)$ arbitrarily close to the corresponding level-set mass, then let the errors decrease to zero. Taking increasing finite index sets gives, by monotone convergence,
\[
 \sum_{j\in\Z}4^j\mu\{|f|\ge2^j\}\le2881B_\mu\|f\|^2 .
\]
If $2^k\le t<2^{k+1}$, then
$3\sum_{j:\,2^j\le t}4^j=3\sum_{j\le k}4^j=4^{k+1}>t^2$.
At $t=0$ both sides are zero. Integrating this pointwise estimate and applying Tonelli,
\[
 \int|f|^2d\mu\le3\sum_{j\in\Z}4^j\mu\{|f|\ge2^j\}
 \le8643B_\mu\|f\|^2.
\]
Thus $C_R\le8643B_\mu$ and Lemma \ref{lem-real} gives the asserted upper bound $2\cdot8643=17286$.
\end{proof}

\Needspace{5\baselineskip}
\section*{Code availability}
The associated Lean formalization project is available at
\href{https://github.com/alizeisnotalice/PTZ-Lean}{github.com/alizeisnotalice/PTZ-Lean}.
The mathematical proofs in this manuscript are presented independently of the extent of the corresponding formalization.

\section*{AI assistance and author responsibility}
The authors used OpenAI Codex for mathematical reasoning, proof development, literature searches, drafting, revision and \LaTeX{} typesetting. In particular, Codex assisted with the potential estimates and the passage from equilibrium measures to the embedding inequality. OpenAI ChatGPT assisted with the present revision and typesetting. The authors take full responsibility for the content of this paper.

\end{document}